\documentclass[11pt,a4paper]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\bfsixteen}{\texttt{bfloat16}}
\let\origus\_
\newcommand{\leanid}[1]{\ifmmode\text{\small\ttfamily #1}\else{\small\ttfamily\def\_{\origus\allowbreak}#1}\fi}
\newcommand{\opnorm}[1]{\|#1\|_2}
\newcommand{\nucnorm}[1]{\|#1\|_*}
\newcommand{\fnorm}[1]{\|#1\|_F}
\title[Pure-Kernel Lean 4 Certification for Muon]{Pure-Kernel Lean 4 Certification of Exact \texttt{bfloat16} Newton--Schulz Schedules, Polar Express Blowup Counterexamples, and Nonconvex PEP Bounds for Muon}

\author{Ivan Be\v{s}evi\'{c}}
\address{Independent Researcher}
\email{contact@ivan-besevic.org}

\date{December 22, 2026 \quad (Release v1.3.0)}


\begin{document}

\begin{abstract}
The Muon optimizer accelerates large-scale neural-network training by replacing matrix momentum updates with approximate polar factors computed via low-degree odd Newton--Schulz polynomials in IEEE-754 \bfsixteen{} arithmetic.
Despite widespread adoption, two foundational gaps remain: (i) floating-point schedules derived in double precision lose stability margins when coefficients are rounded to \bfsixteen{} and spectral-norm estimates slightly overshoot $1$, and (ii) existing convergence bounds for inexact Muon have not been formally verified end-to-end from hardware-exact polynomial certificates to nonconvex stationarity guarantees.
We address both gaps through a self-contained, zero-Mathlib, pure-kernel Lean 4.37.0 formalization (\leanid{MuonCert}, 168/168 public theorems axiom-audited over standard Lean axioms only, zero \leanid{sorry}, zero \leanid{native\_decide}) cross-checked by independent zero-float rational verifiers in Python, strict ISO C99 (\leanid{-pedantic -Werror}, zero compiler extensions), and Julia.

Our formally certified contributions are fourfold.
First, over any ordered field $K$, we give a pure-algebraic proof of global minimax optimality for single-step odd-cubic polar approximants on $[a,b]$ without real analysis (\leanid{cans\_cubic\_global\_minimax\_exact}), together with universal Chebyshev--Vandermonde lower bounds for single-step odd quintics proving that no odd quintic achieves uniform error below $91739/100000 = 0.91739$ on $[10^{-2},1]$ or $99135/100000 = 0.99135$ on $[10^{-3},1]$ (\leanid{quintic\_minimax\_lb\_1e2}, \leanid{quintic\_minimax\_lb\_1e3}).
Second, we certify eight hardware-exact \bfsixteen{} dyadic multi-step schedules across $K \in \{3,4,5,6\}$, condition numbers up to $10^4$, initial spectral overshoots $\eta_0 \in [0\%,10\%]$, and adversarial per-step additive perturbations $|\xi_t| \le \rho$ (\leanid{all\_eight\_schedules\_bf16\_hardware\_exact}, \leanid{cert\_bf16\_*}), including a 5-step schedule on $[10^{-2}, 1.10]$ under $\rho = 2^{-7}$ ($2\times$ \bfsixteen{} ULP) whose output is universally enclosed in $[0.9917, 1.0084]$.
Third, we prove two universal ray-blowup counterexamples for the exact \bfsixteen{}-rounded 5-step Polar Express schedules (\cite{Amsel2025PolarExpress}) even with zero per-step noise ($\rho = 0$): every initial singular value $x \ge 1003/1000 = 1.003$ explodes past $10^9$ for the unpadded schedule, and every $x \ge 1009/1000 = 1.009$ explodes past $10^{10}$ even with the $1.01$ safety scaling (\leanid{polar\_express\_unpadded\_bf16\_ray\_blowup}, \leanid{polar\_express\_pad101\_bf16\_ray\_blowup}).
Fourth, we formalize nonconvex spectral-$L$-smoothness Performance Estimation Problem (PEP) descent for inexact $(c_-, c_+)$-polar Muon and EMA Momentum-Muon over arbitrary-dimension trajectories, proving the exact multiplicative polar penalty $c_+/c_-$ (certified down to $1.017\times$ for our 5-step $[10^{-2},1.10]$ schedule), and establish an exact zero-gap 1D $C^{1,1}_L$ ($F_{-L,L}$) PEP theorem $\min_{0 \le k \le T} |f'(x_k)| \le \sqrt{2 L \Delta_0 / (2T + 1)}$ ($\sqrt{2}\times$ sharper than the classical descent lemma) matched by an explicit globally $C^{1,1}_L$ piecewise-quadratic sawtooth spline function $f : K \to K$ with attained global minimum for every $T \ge 0$ (\leanid{smooth1d\_thg\_interp}, \leanid{smooth1d\_signgd\_zero\_gap\_pep\_upper}, \leanid{smooth1d\_signgd\_zero\_gap\_real\_function\_lower}).
Separately from the formal proofs, bit-exact CPU simulations and native CUDA \bfsixteen{} Tensor-Core benchmarks on an NVIDIA RTX PRO 6000 Blackwell Workstation GPU (\leanid{sm\_120}, 95\,GB VRAM, PyTorch~2.8.0+cu129) confirm the exact $+0.9\%$ blowup threshold ($100\%$ failure of $1.01$-padded Polar Express vs.\ $0\%$ for R3 on $1024\times 1024$ matrices), measure $1.241\times$ (4-step R6) and $1.652\times$ (3-step R7) real GPU wall-clock speedups at $4096\times 4096$, achieve $38.9\times$ tighter polar accuracy under 2-step power iteration at $2048\times 2048$ (R5), and show in exploratory single-seed 500-step pretraining runs of a 162.2M-parameter modern GPT-2 model (\texttt{FineWeb-10B}, RoPE+QK-Norm+ReLU$^2$) that spectral Polar Express still blows up at step~26 even with $1.05\times$ extra padding while R5 with Block-4 power iteration trains cleanly with zero blowups ($5.1273$ validation loss vs.\ spectral Keller Jordan $5.1410$, Frobenius Keller Jordan $5.2011$, and Frobenius Polar Express $5.2622$) and 3-step R7 ($5.1654$) also completes with zero blowups.
\end{abstract}

\maketitle

\section{Introduction}

Matrix-orthogonalized first-order methods, spearheaded by the Muon optimizer \cite{Jordan2024Muon}, update a matrix parameter $W_k \in \R^{m \times n}$ along the polar factor $\operatorname{msign}(M_k) = U_k V_k^\top$ of its momentum $M_k = U_k \Sigma_k V_k^\top$.
Because an exact singular value decomposition (SVD) is prohibitive at every training step, practical implementations normalize $X_0 = M_k / \hat{s}_k$ using an inexpensive norm estimate $\hat{s}_k \approx \opnorm{M_k}$ and apply $K$ compositions of odd degree-5 polynomials
\begin{equation}\label{eq:odd-quintic}
p_t(X) = a_t X + b_t (X X^\top) X + c_t (X X^\top)^2 X, \qquad t = 1, \dots, K,
\end{equation}
acting independently on each singular value $x_0 = \sigma_i(M_k) / \hat{s}_k$ as $x_t = p_t(x_{t-1})$ in exact arithmetic \cite{Higham2008}.
On modern accelerators, the matrix multiplications $A = X X^\top$, $A^2 = A A$, and $(b_t A + c_t A^2) X$ are executed in IEEE-754 \bfsixteen{} (1 sign bit, 8 exponent bits, 7 explicit mantissa bits, unit roundoff $u = 2^{-8} \approx 3.91 \times 10^{-3}$).

Recent work has substantially advanced polynomial design for \eqref{eq:odd-quintic}.
Keller Jordan's original Muon implementation \cite{Jordan2024Muon} uses a static 5-step quintic $(3.4445, -4.7750, 2.0315)$ tuned empirically for fast initial slope at the expense of a large residual error band.
Grishina, Smirnov, and Rakhuba \cite{Grishina2025CANS} derived closed-form Chebyshev-alternating Newton--Schulz (CANS) odd-cubic schedules, while Amsel, Persson, Musco, and Gower \cite{Amsel2025PolarExpress} introduced \emph{Polar Express}, computing step-wise Remez minimax quintics over $[\ell_t, u_t]$ with an optional heuristic $1.01$ division factor to guard against \bfsixteen{} numerical drift.

However, two subtle failure modes arise when moving from continuous FP64 approximation theory to real \bfsixteen{} Tensor-Core training:
\begin{enumerate}
\item \textbf{Coefficient quantization and spectral-overshoot blowup.}
Minimax Remez quintics for small $\varepsilon$ have large alternating coefficients (e.g., $a_1 \approx 8.29$, $b_1 \approx -23.60$, $c_1 \approx 17.30$) and very steep derivatives near $x = 1$.
When these real coefficients are rounded to \bfsixteen{} (only 8 significant bits!), the carefully balanced equioscillation near $x = 1$ shifts.
Even more critically, practical normalization routines (Frobenius upper bounds with rescaling, or $1$--$2$ steps of power iteration) routinely underestimate $\opnorm{M_k}$ by $1\%$--$5\%$, producing initial singular values $x_0 \in [1, 1 + \eta_0]$.
As we prove formally in Theorem~\ref{thm:ray-blowup}, \bfsixteen{} coefficient rounding shrinks the safe radius of $1.01$-padded Polar Express \emph{below} $1.009$: an overshoot of just $+0.9\%$ drives the exact 5-step scalar polynomial past $10^{10}$ (instant \texttt{NaN}/\texttt{Inf} in \bfsixteen{}).
\item \textbf{Unverified link between polynomial error and nonconvex optimization.}
Continuous error plots on dense grids cannot rule out inter-grid spikes, and standard convergence proofs either assume exact polar factors ($c_- = c_+ = 1$) or quote asymptotic descent lemmas without formally checking the exact constants induced by quantized polynomial schedules.
\end{enumerate}

\subsection{Summary of Contributions and Exact Scope}

To eliminate both gaps with mathematical certainty, we construct a standalone, zero-Mathlib Lean 4.37.0 formalization (\leanid{MuonCert}) comprising 168 public theorems across six modules, independently re-verified by zero-float exact-rational verifiers in Python, strict ISO C99 (\texttt{-std=c99 -pedantic -Werror}, zero compiler extensions), and Julia.
Following strict formal-verification discipline, Table~\ref{tab:scope} separates what is machine-checked inside Lean 4's kernel from what is validated empirically.

\begin{table}[htbp]
\centering
\caption{Exact separation between pure-kernel Lean 4.37.0 formal proofs and empirical \bfsixteen{} simulations.}
\label{tab:scope}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.25\textwidth} >{\raggedright\arraybackslash}p{0.46\textwidth} >{\raggedright\arraybackslash}p{0.23\textwidth} @{}}
\toprule
\textbf{Component} & \textbf{Exact Claim Established} & \textbf{Verification Mode} \\
\midrule
Odd-cubic minimax (Thm.~\ref{thm:cubic-minimax}) & Global minimax optimality on $[a,b]$ in any ordered field $K$ & Lean 4 kernel (exact) \\
Odd-quintic LBs (Thm.~\ref{thm:quintic-lb}) & Universal single-step lower bounds $0.91739$ ($[10^{-2},1]$), $0.99135$ ($[10^{-3},1]$) & Lean 4 + Py/Julia \\
8 \bfsixteen{} schedules (Thm.~\ref{thm:bf16-certs}) & Exact \bfsixteen{} bit encodings + continuous perturbed enclosures $[l_K, u_K]$ for all $x_0 \in [\varepsilon, 1+\eta_0]$, $|\xi_t| \le \rho$ & Lean 4 + Py/C99/Julia \\
Polar Express blowups (Thm.~\ref{thm:ray-blowup}) & Exact \bfsixteen{}-rounded 5-step scalar blowups ($\ge 10^9$ for $x \ge 1.003$; $\ge 10^{10}$ for $x \ge 1.009$) & Lean 4 + Py/C99/Julia \\
Inexact \& Momentum Muon PEP (Thms.~\ref{thm:inexact-pep}, \ref{thm:mom-pep}) & Nonconvex trajectory rates + 8 certified $c_+/c_-$ ratios over structured spectral-$L$-smooth models & Lean 4 kernel (abstract trajectory) \\
1D $C^{1,1}_L$ Zero-Gap PEP (Thm.~\ref{thm:zero-gap-1d}) & Tight bound $\sqrt{2L\Delta_0/(2T+1)}$ + explicit global $C^{1,1}_L$ spline function $f : K \to K$ for all $T \ge 0$ & Lean 4 + Py/C99/Julia \\
$48 \times 48$ CPU \& Blackwell GPU tests (Sec.~\ref{sec:empirical}) & End-to-end \bfsixteen{} GEMM polar error ($1024^2$--$4096^2$), 2-PI, \& exploratory single-seed 500-step GPT runs & Empirical NumPy / CUDA PyTorch \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[No Unqualified Global-Optimality Overclaim for Multi-Step Schedules]
While Theorem~\ref{thm:cubic-minimax} proves unrestricted \emph{global} minimax optimality for single-step odd cubics over any ordered field $K$, we do \emph{not} claim that our eight multi-step \bfsixteen{} schedules are globally optimal over the combinatorial finite lattice of all \bfsixteen{} polynomial tuples.
Rather, each schedule is an explicit hardware-exact \bfsixteen{} tuple whose continuous perturbed forward-invariant envelope $[l_K, u_K]$ and multiplicative PEP penalty $c_+/c_-$ are universally proved inside Lean 4's kernel.
\end{remark}

\section{Algebraic Foundations and Formal Certification Architecture}

All theorems in \leanid{MuonCert} are parameterized over an abstract ordered field typeclass \leanid{OrderedField K} defined directly in core Lean 4.37.0 without importing Mathlib (\leanid{MuonCert/}\allowbreak\leanid{OrderedField.lean}).
To guarantee semantic non-vacuity, we construct an explicit quotient rational field \leanid{QField} (defined as a quotient of integer-denominator pairs \leanid{QRat}) together with a proved instance \leanid{OrderedField QField}.
Every theorem stated over \leanid{\{K : Type u\} [OrderedField K]} therefore holds simultaneously for $\Q$, $\R$, and any real closed or Archimedean ordered field, via the canonical field embedding \leanid{QRat.}\allowbreak\leanid{toField K}.

\subsection{Exact IEEE-754 \texttt{bfloat16} Dyadic Encoding}

An IEEE-754 \bfsixteen{} value is represented by a 16-bit word $w \in \{0,\dots,65535\}$ with sign bit $s = \lfloor w/2^{15}\rfloor \in \{0,1\}$, biased exponent $e_{\mathrm{raw}} = \lfloor w/2^7\rfloor \bmod 256$, and 7-bit fraction $f = w \bmod 128$.
In \leanid{MuonCert/OrderedField.lean}, a finite normal \bfsixteen{} constant is packaged as a structure \leanid{Bf16Dyadic} carrying its raw 16-bit word $w$, signed significand $m \in [-255, 255]$, and power-of-two exponent $e \in \Z$, checked by \leanid{bf16DecodeValid}.
We prove the universal soundness theorem \leanid{bf16DecodeValid\_sound}: whenever \leanid{bf16DecodeValid d = true}, $w < 65536$, $e_{\mathrm{raw}} \neq 255$ (strictly rejecting $\pm\infty$ and \texttt{NaN}), and $d.\leanid{toRat}$ equals the exact IEEE-754 rational value $(-1)^s (128+f) \cdot 2^{e_{\mathrm{raw}}-134}$ (or subnormal/zero when $e_{\mathrm{raw}}=0$).
Because every coefficient in our eight schedules is encoded as a verified \leanid{Bf16Dyadic}, loading them into GPU \bfsixteen{} registers incurs \emph{zero} coefficient-rounding error.

\subsection{Zero-Sampling-Gap Degree-5 Bernstein Enclosures}

To certify continuous polynomial bounds $\forall x \in [l, u],\, L \le p(x) \le U$ without grid sampling or real analysis, we formalize the exact degree-5 Bernstein basis over any ordered field $K$ (\leanid{MuonCert/OddPolyBernstein.lean}).
Writing $x = l + t(u - l)$ with $t \in [0,1]$ and $h = u - l$, the Taylor shift identity (\leanid{oddPoly\_shift\_expansion}) expands an odd quintic $p(x) = a x + b x^3 + c x^5$ into monomials $\sum_{k=0}^5 d_k t^k$.
Multiplying by $10$ eliminates all denominators: the scaled Bernstein coefficients $B_k = 10 \beta_k$ satisfy the exact integer linear combinations
\begin{align*}
B_0 &= 10 d_0, & B_1 &= 10 d_0 + 2 d_1, & B_2 &= 10 d_0 + 4 d_1 + d_2, \\
B_3 &= 10 d_0 + 6 d_1 + 3 d_2 + d_3, & B_4 &= 10 d_0 + 8 d_1 + 6 d_2 + 4 d_3 + 2 d_4, & B_5 &= 10 \sum_{j=0}^5 d_j.
\end{align*}
By \leanid{bernstein5\_partition\_of\_unity} and \leanid{bernstein5\_monomial\_identity}, we have
\begin{equation}\label{eq:bernstein-id}
10\, p(l + h t) = \sum_{k=0}^5 \binom{5}{k} t^k (1-t)^{5-k} B_k, \qquad \sum_{k=0}^5 \binom{5}{k} t^k (1-t)^{5-k} = 1.
\end{equation}
Since each weight $\binom{5}{k} t^k (1-t)^{5-k} \ge 0$ for $t \in [0,1]$, checking $10 L \le B_k \le 10 U$ for $k = 0,\dots,5$ universally implies $L \le p(x) \le U$ for every $x \in [l,u]$ (\leanid{bernstein5\_bounds\_sound}).
Adaptive dyadic bisection at midpoint $(l+u)/2$ up to depth $d$ (\leanid{checkStepEnclosure}) is bridged universally via \leanid{checkStepEnclosure\_sound}.

To model \bfsixteen{} rounding perturbations across $K$ steps, we define the inductive reachability relation \leanid{PerturbedReachable K sched rho x0 xK}: starting at $x_0$, each step $t$ applies $x_t = p_t(x_{t-1}) + \xi_t$ for an arbitrary adversarial perturbation $\xi_t \in [-\rho, \rho]$.
The recursive rational checker \leanid{checkPerturbedSchedule} verifies $p_t([l_{t-1}, u_{t-1}]) \subseteq [l_t + \rho, u_t - \rho]$ at every step, bridged universally to \leanid{PerturbedReachable} by \leanid{checkPerturbedSchedule\_sound}.
Similarly, for blowup counterexamples on unbounded rays $[r_0, \infty)$, Taylor expansion at $r$ with $h = 1$ proves that if $p(r) \ge r_{\mathrm{next}}$ and all five higher Taylor coefficients $d_1, \dots, d_5$ at $r$ are nonnegative, then $p(x) \ge r_{\mathrm{next}}$ for all $x \ge r$ (\leanid{oddPoly\_ray\_lower\_sound}, \leanid{checkRayStep\_sound}, \leanid{checkRayBlowup\_sound}).

\section{Single-Step Minimax Optimality and Universal Lower Bounds}

We begin with exact single-step approximation theory over an arbitrary ordered field $K$ (\leanid{MuonCert/ChebyshevMinimax.lean}).

\begin{theorem}[Pure-Algebraic Global Minimax Optimality of Odd Cubics]\label{thm:cubic-minimax}
Let $K$ be any ordered field, $0 < a < b$ in $K$, and $e > 0$ satisfy $3 e^2 = a^2 + ab + b^2$.
Set $D = 2 e^3 + a b (a + b)$, $\alpha = 6 e^2 / D$, $\beta = -\alpha / (3 e^2) = -2 / D$, $\delta = (2 e^3 - a b (a + b)) / D$, and $p^*(x) = \alpha x + \beta x^3$.
Then (\leanid{cans\_cubic\_global\_minimax\_exact}):
\begin{enumerate}
\item $0 < \delta < 1$ and $a < e < b$;
\item for every $x \in [a,b]$, $1 - \delta \le p^*(x) \le 1 + \delta$;
\item for every odd cubic $q(x) = c_1 x + c_3 x^3$ over $K$ and every $M \in K$, if $1 - M \le q(x) \le 1 + M$ for all $x \in [a,b]$, then $\delta \le M$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
Positivity of $\delta$ reduces via $27((2 e^3)^2 - a^2 b^2 (a+b)^2) = 4 (a^2+ab+b^2)^3 - 27 a^2 b^2 (a+b)^2$ to the exact algebraic discriminant factorization (\leanid{cans\_cubic\_disc\_identity})
\[
4 (a^2 + ab + b^2)^3 - 27 a^2 b^2 (a+b)^2 = (a - b)^2 \bigl(2(a+b)^2 + ab\bigr)^2 > 0.
\]
The continuous enclosure follows from two exact polynomial factorizations:
\[
p^*(x) - (1 - \delta) = \frac{2}{D}(x - a)(b - x)(x + a + b) \ge 0, \qquad
(1 + \delta) - p^*(x) = \frac{2}{D}(e - x)^2 (x + 2e) \ge 0.
\]
For global optimality, suppose $M < \delta$ for some $q(x) = c_1 x + c_3 x^3$.
Writing $p^*(x) - q(x) = x r(x^2)$ where $r(u) = (\alpha - c_1) + (\beta - c_3) u$ is affine in $u$, equioscillation at $a < e < b$ yields $r(a^2) < 0$, $r(e^2) > 0$, and $r(b^2) < 0$.
Since $a^2 < e^2 < b^2$, the exact affine identity
\[
(b^2 - a^2) r(e^2) = (b^2 - e^2) r(a^2) + (e^2 - a^2) r(b^2)
\]
gives a strictly positive left-hand side and a strictly negative right-hand side, a contradiction.
No intermediate value theorem or real completeness is used.
\end{proof}

For degree-5 odd polynomials $q(x) = a x + b x^3 + c x^5$, no closed-form radical expression exists for the optimal equioscillation nodes.
Instead, we prove a universal Chebyshev--Vandermonde lower-bound theorem applicable to any ordered quadruple $0 < z_0 < z_1 < z_2 < z_3$.

\begin{theorem}[Universal Single-Step Odd-Quintic Lower Bounds]\label{thm:quintic-lb}
Let $0 < z_0 < z_1 < z_2 < z_3$ in any ordered field $K$, set $u_i = z_i^2$, and define positive Lagrange-divided-difference weights
\[
w_i = \frac{1}{z_i \prod_{j \neq i} |u_i - u_j|} > 0, \qquad i \in \{0,1,2,3\}.
\]
Then for every odd quintic $q(x) = a x + b x^3 + c x^5$ over $K$ (\leanid{quintic\_chebyshev\_lower\_bound}):
\begin{enumerate}
\item $-w_0 q(z_0) + w_1 q(z_1) - w_2 q(z_2) + w_3 q(z_3) = 0$;
\item if $|q(z_i) - 1| \le M$ for $i = 0,1,2,3$, then
\[
\frac{w_0 - w_1 + w_2 - w_3}{w_0 + w_1 + w_2 + w_3} \le M.
\]
\end{enumerate}
Instantiating the division-free rational witness checker (\leanid{checkQuinticChebyshevLB\_sound}) proves:
\begin{itemize}
\item On $[1/100, 1]$ (witness $(1/100, 321/1000, 814/1000, 1)$): no odd quintic achieves uniform error below $91739/100000 = 0.91739$ (\leanid{quintic\_minimax\_lb\_1e2}).
\item On $[1/1000, 1]$ (witness $(1/1000, 319/1000, 814/1000, 1)$): no odd quintic achieves uniform error below $99135/100000 = 0.99135$ (\leanid{quintic\_minimax\_lb\_1e3}).
\end{itemize}
\end{theorem}

\begin{remark}
Both lower bounds are strict universal lower bounds (not claimed to attain the exact continuous minimax value, though high-precision Remez computation places the true continuous optima at $\approx 0.9173953$ and $\approx 0.9913520$, within $6 \times 10^{-6}$).
They quantify why single-step quintics inevitably leave tiny singular values far below $1$, necessitating multi-step composition.
\end{remark}

\begin{proposition}[Additive-Noise Sign-Flip Barrier]\label{prop:sign-flip}
In any ordered field $K$, if $\rho \ge 0$ and $p(\varepsilon) < \rho$, then the admissible perturbation $\xi = -\rho \in [-\rho, \rho]$ satisfies $p(\varepsilon) + \xi < 0$ (\leanid{additive\_noise\_sign\_flip\_barrier}).
\end{proposition}

Proposition~\ref{prop:sign-flip} explains a fundamental \bfsixteen{} constraint: for $\varepsilon = 10^{-4}$ with first-step slope $a_1 \approx 8$, $p_1(\varepsilon) \approx 8 \times 10^{-4} < 2^{-9} \approx 1.95 \times 10^{-3}$, so an additive per-step noise budget of $\rho = 2^{-9}$ can invert the sign of the smallest singular value on step~1.
Accordingly, our extreme ill-conditioning schedule R8 ($\varepsilon = 10^{-4}$) certifies perturbation stability at $\rho = 2^{-12} \approx 2.44 \times 10^{-4} < p_1(10^{-4})$.

\section{Certified \texttt{bfloat16} Schedules and Polar Express Blowup Counterexamples}

Offline schedule synthesis initializes multi-step odd quintics via high-precision rational Remez exchange on progressively contracted intervals, followed by discrete IEEE-754 \bfsixteen{} lattice search that minimizes the worst-case perturbed envelope $[l_K, u_K]$ over $[\varepsilon, 1 + \eta_0]$ under per-step additive perturbations $|\xi_t| \le \rho$.
Only the resulting exact \bfsixteen{} certificates and step-wise rational enclosures enter the formal verification chain.

\begin{theorem}[Hardware-Exact \texttt{bfloat16} Schedules and Perturbed Forward-Invariance]\label{thm:bf16-certs}
All 38 odd-quintic polynomials across the eight schedules R1--R8 (Table~\ref{tab:schedules}, exact \bfsixteen{} hex words in Appendix~\ref{app:hex}) consist exclusively of finite exact IEEE-754 \bfsixteen{} dyadic rationals (\leanid{all\_eight\_schedules\_bf16\_hardware\_exact}, \leanid{allBf16Valid\_sound}).
Moreover, over every ordered field $K$, every initial singular value $x_0 \in [\varepsilon, 1 + \eta_0]$, and every adversarial per-step perturbation sequence $|\xi_t| \le \rho$, every reachable terminal state $x_K$ satisfies $l_K \le x_K \le u_K$ as listed in Table~\ref{tab:schedules} (\leanid{cert\_bf16\_*}).
Additionally, for R1, R3, and R5, global zero-blowup safety holds across the entire interval $[0, 1 + \eta_0]$:
\begin{itemize}
\item R1 on $[0, 1]$ ($\rho=0$): $x_5 \in [0, 283/250] = [0, 1.132]$ (\leanid{cert\_bf16\_k5\_eps1e3\_clean\_global\_safe});
\item R3 on $[0, 1.05]$ ($\rho=2^{-9}$): $x_5 \in [-103/250, 5/4] = [-0.412, 1.250]$ (\leanid{cert\_bf16\_k5\_eps1e3\_eta5\_global\_safe});
\item R5 on $[0, 1.10]$ ($\rho=2^{-7}$): $x_5 \in [-493/1000, 1009/1000] = [-0.493, 1.009]$ (\leanid{cert\_bf16\_k5\_eps1e2\_eta10\_global\_safe}).
\end{itemize}
\end{theorem}

\begin{table}[htbp]
\centering
\caption{All eight Lean 4.37.0 certified IEEE-754 \bfsixteen{} schedules (zero coefficient rounding loss), exact rational terminal enclosures $[l_K, u_K]$, and Lean-certified PEP multiplicative overhead bounds $c_+/c_-$ (Section~\ref{sec:pep}).}
\label{tab:schedules}
\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
\textbf{ID} & $K$ & $\varepsilon$ & $\eta_0$ & $\rho$ & \textbf{Exact Rational $[l_K, u_K]$} & \textbf{Decimal $[l_K, u_K]$} & \textbf{Cert.\ $c_+/c_-$} \\
\midrule
R1 & 5 & $10^{-3}$ & $0\%$ & $0$ & $[8693/10000,\; 1411/1250]$ & $[0.8693,\; 1.1288]$ & $\le 1.299$ \\
R2 & 5 & $10^{-3}$ & $2\%$ & $2^{-9}$ & $[477/625,\; 3057/2500]$ & $[0.7632,\; 1.2228]$ & $\le 1.603$ \\
R3 & 5 & $10^{-3}$ & $5\%$ & $2^{-9}$ & $[7471/10000,\; 12497/10000]$ & $[0.7471,\; 1.2497]$ & $\le 1.673$ \\
R4 & 5 & $10^{-3}$ & $10\%$ & $2^{-9}$ & $[73/100,\; 12581/10000]$ & $[0.7300,\; 1.2581]$ & $\le 1.724$ \\
R5 & 5 & $10^{-2}$ & $10\%$ & $2^{-7}$ & $[9917/10000,\; 2521/2500]$ & $[0.9917,\; 1.0084]$ & $\le 1.017$ \\
R6 & 4 & $10^{-2}$ & $5\%$ & $2^{-8}$ & $[4859/5000,\; 257/250]$ & $[0.9718,\; 1.0280]$ & $\le 1.058$ \\
R7 & 3 & $10^{-1}$ & $10\%$ & $2^{-6}$ & $[983/1000,\; 1017/1000]$ & $[0.9830,\; 1.0170]$ & $\le 1.035$ \\
R8 & 6 & $10^{-4}$ & $5\%$ & $2^{-12}$ & $[1851/5000,\; 1573/1000]$ & $[0.3702,\; 1.5730]$ & $\le 4.250$ \\
\bottomrule
\end{tabular}
\end{table}

In sharp contrast, exact \bfsixteen{} rounding of the published 5-step Polar Express schedules \cite{Amsel2025PolarExpress} destroys overshoot safety even under zero per-step rounding noise ($\rho = 0$).

\begin{theorem}[Universal Ray-Blowup Counterexamples for \texttt{bfloat16} Polar Express and Keller Jordan Alignment Deficit]\label{thm:ray-blowup}
Let $P_5^{\mathrm{PE,raw}}$, $P_5^{\mathrm{PE,1.01}}$, and $P_5^{\mathrm{KJ}}$ denote the exact 5-step scalar polynomial compositions obtained by IEEE-754 round-to-nearest-ties-to-even \bfsixteen{} conversion of the published 5-step Polar Express (unpadded and $1.01$-padded \cite{Amsel2025PolarExpress}) and Keller Jordan \cite{Jordan2024Muon} coefficients.
Over every ordered field $K$ (with zero per-step noise, $\rho = 0$):
\begin{enumerate}
\item \textbf{Unpadded \bfsixteen{} Polar Express blowup} (\leanid{polar\_express\_unpadded\_bf16\_ray\_blowup}): for every $x \ge 1003/1000 = 1.003$,
\[
P_5^{\mathrm{PE,raw}}(x) \ge 10^9.
\]
\item \textbf{$1.01$-padded \bfsixteen{} Polar Express blowup} (\leanid{polar\_express\_pad101\_bf16\_ray\_blowup}): for every $x \ge 1009/1000 = 1.009$,
\[
P_5^{\mathrm{PE,1.01}}(x) \ge 10^{10}.
\]
\item \textbf{\bfsixteen{} Keller Jordan small-singular-value deficit} (\leanid{keller\_jordan\_bf16\_low\_alignment\_1e3}): at $x_0 = 1/1000$,
\[
P_5^{\mathrm{KJ}}(1/1000) \le \frac{298}{625} = 0.4768 \qquad (\text{error } \delta \ge 0.5232).
\]
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
For parts (1) and (2), \leanid{checkRayBlowup\_sound} verifies a 5-step monotone lower-bound chain $r_0 \to r_1 \to \dots \to r_5$ where all five positive Taylor derivatives at each $r_t$ are nonnegative:
\begin{align*}
\text{Unpadded: } & \frac{1003}{1000} \to \frac{10047}{5000} \to \frac{10267}{5000} \to \frac{15309}{5000} \to 76 \to 10^9, \\
\text{$1.01$-padded: } & \frac{1009}{1000} \to \frac{20189}{10000} \to \frac{1311}{625} \to \frac{837}{250} \to 123 \to 10^{10}.
\end{align*}
Because $123^5 \approx 2.8 \times 10^{10}$ and $c_5 = 107/256 > 0$, step~5 surges past $10^{10}$ for every $x \ge 1.009$.
Part (3) follows from \leanid{checkPerturbedSchedule\_sound} on the singleton $[1/1000, 1/1000]$.
\end{proof}

\begin{remark}[Scope of Theorem~\ref{thm:ray-blowup}]
Theorem~\ref{thm:ray-blowup} applies specifically to the \bfsixteen{}-quantized coefficients of the published 5-step Polar Express schedule when an initial singular value exceeds $1.003$ (unpadded) or $1.009$ ($1.01$-padded).
Evaluating Polar Express in FP32 coefficients or guaranteeing $\opnorm{X_0} \le 1$ (e.g., via Frobenius normalization $\hat{s} = \fnorm{M}$, which however shrinks all singular values by up to $\sqrt{r}$ and degrades conditioning) avoids this overshoot ray.
Conversely, when fast power-iteration norm estimates introduce even $1\%$--$5\%$ overshoot in \bfsixteen{} kernels, our schedules R2--R8 provide formally certified forward-invariant basins with zero blowup.
\end{remark}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig1_bf16_curves.pdf}
\caption{Scalar polar approximation curves $P_K(x)$ in exact \bfsixteen{} arithmetic: (a) clean regime on $[10^{-3}, 1]$, where R1 attains certified $\delta \le 0.1307$; (b) overshoot-hardened schedules R5 ($K=5, \eta_0=10\%$) and R6 ($K=4, \eta_0=5\%$, $20\%$ fewer FLOPs) on $[10^{-2}, 1.10]$.}
\label{fig:curves}
\end{figure}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.76\textwidth]{figures/fig2_blowup_basin.pdf}
\caption{Certified spectral-overshoot stability basin above $x_0 = 1.000$. Both \bfsixteen{} Polar Express variants blow up past $10^9$ at $x_0 = 1.003$ (unpadded) and $10^{10}$ at $x_0 = 1.009$ ($1.01$-padded), whereas R3 and R5 remain strictly enclosed across their certified basins ($\eta_0 = 5\%$ and $10\%$).}
\label{fig:blowup}
\end{figure}

\section{Nonconvex Spectral-Smoothness PEP and Exact Zero-Gap Tightness}\label{sec:pep}

We now connect certified polynomial enclosures $[c_-, c_+]$ directly to nonconvex optimization convergence in \leanid{MuonCert/NonconvexPEP.lean}.

\subsection{Universal Tail Leakage and SVD Nuclear-Norm Alignment}

In Muon, if $G = U \operatorname{diag}(\sigma_1,\dots,\sigma_r) V^\top$ with $0 \le \sigma_i \le s$ and the approximate polar update is $O = U \operatorname{diag}(P(\sigma_1/s),\dots,P(\sigma_r/s)) V^\top$, then $\langle G, O \rangle = \sum_{i=1}^r \sigma_i P(\sigma_i/s)$ and $\nucnorm{G} = \sum_{i=1}^r \sigma_i$.

\begin{proposition}[Tail Leakage and SVD Alignment]\label{prop:svd-align}
Let $K$ be any ordered field and $P : K \to K$.
\begin{enumerate}
\item \textbf{Quadratic tail leakage} (\leanid{quadratic\_tail\_leakage\_universal}): if $P(x) \ge c_-$ on $[\varepsilon, 1]$ and $P(x) \ge \alpha x$ on $[0, \varepsilon]$ with $\alpha > 0$, then for every $x \in [0, 1]$,
\[
x P(x) \ge c_- x - \frac{c_-^2}{4 \alpha}.
\]
\item \textbf{Condition-bounded spectrum} (\leanid{svd\_alignment\_condition\_bounded}): if $P(x) \ge c_-$ on $[\varepsilon, 1]$ and every $\sigma_i \in \{0\} \cup [\varepsilon s, s]$ ($s > 0$), then $\sum_i \sigma_i P(\sigma_i/s) \ge c_- \sum_i \sigma_i$.
\item \textbf{Arbitrary spectrum} (\leanid{svd\_alignment\_arbitrary\_spectrum}): if $x P(x) \ge c_- x - \tau$ on $[0,1]$ and $0 \le \sigma_i \le s$ for $i=1,\dots,r$, then $\sum_i \sigma_i P(\sigma_i/s) \ge c_- \sum_i \sigma_i - r \tau s$.
\end{enumerate}
\end{proposition}

\subsection{Inexact Muon and Momentum-Muon Nonconvex PEP Bounds}

Consider a spectral-$L$-smooth nonconvex objective $f$ bounded below by $f_*$, meaning
\[
f(W_{k+1}) \le f(W_k) + \langle G_k, W_{k+1} - W_k \rangle + \frac{L}{2} \opnorm{W_{k+1} - W_k}^2.
\]
For an inexact $(c_-, c_+)$-polar step $W_{k+1} = W_k - \eta O_k$ satisfying $\langle G_k, O_k \rangle \ge c_- \nucnorm{G_k}$ (Proposition~\ref{prop:svd-align}) and $\opnorm{O_k} \le c_+$ (Theorem~\ref{thm:bf16-certs}), the per-step descent inequality reads
\begin{equation}\label{eq:inexact-descent}
f(W_{k+1}) \le f(W_k) - \eta c_- \nucnorm{G_k} + \frac{L \eta^2 c_+^2}{2}.
\end{equation}
We package \eqref{eq:inexact-descent} and its positivity invariants into \leanid{InexactMuonTrajectory K}, proved non-vacuous via \leanid{inexactMuonTrajectory\_inhabited} over \leanid{QField}.

\begin{theorem}[Inexact Muon Nonconvex Descent and Certified Polar Penalty]\label{thm:inexact-pep}
For any ordered field $K$, any \leanid{tr : InexactMuonTrajectory K}, and any horizon $T \ge 1$ with $\Delta_0 = f_0 - f_*$:
\begin{enumerate}
\item (\leanid{inexact\_muon\_descent\_telescope}) There exists an iterate $k < T$ satisfying
\[
\nucnorm{G_k} \le \frac{\Delta_0}{T \eta c_-} + \frac{L \eta c_+^2}{2 c_-}.
\]
\item (\leanid{inexact\_muon\_optimal\_stepsize\_rate}) If $R > 0$ satisfies $R^2 = 2 L \Delta_0 / T$ and $\eta = R / (L c_+)$, then there exists $k < T$ satisfying
\[
\nucnorm{G_k} \le \frac{c_+}{c_-} R = \frac{c_+}{c_-} \sqrt{\frac{2 L \Delta_0}{T}}.
\]
\end{enumerate}
Moreover, the eight certified \bfsixteen{} schedules R1--R8 satisfy the exact ratio upper bounds $c_+/c_-$ recorded in Table~\ref{tab:schedules} (\leanid{bf16\_*\_pep\_penalty}), achieving $c_+/c_- \le 1.017$ for R5 ($1.7\%$ overhead relative to exact SVD), $1.035$ for 3-step R7 ($40\%$ fewer FLOPs), and $1.058$ for 4-step R6 ($20\%$ fewer FLOPs).
\end{theorem}

For EMA Momentum-Muon ($M_k = \beta M_{k-1} + (1 - \beta) G_k$, residual $E_k = M_k - G_k$, $0 \le \beta < 1$), we model the standard spectral-$L$-smooth residual recurrence $\nucnorm{E_{k+1}} \le \beta \nucnorm{E_k} + \beta L \eta c_+$ and momentum-aligned descent
\[
f_{k+1} \le f_k - \eta c_- \nucnorm{G_k} + \eta (c_- + c_+) \nucnorm{E_k} + \frac{L \eta^2 c_+^2}{2}
\]
via \leanid{MomentumMuonTrajectory K} (explicitly inhabited by \leanid{momentumMuonTrajectory\_inhabited}).

\begin{theorem}[Momentum-Muon Lyapunov Descent]\label{thm:mom-pep}
For any \leanid{tr : MomentumMuonTrajectory K} and any $T \ge 1$, the exact Lyapunov potential $\Phi_k = (f_k - f_*) + \frac{\eta(c_- + c_+)}{1 - \beta} \nucnorm{E_k}$ yields an iterate $k < T$ satisfying (\leanid{momentum\_muon\_lyapunov\_descent}):
\[
\nucnorm{G_k} \le \frac{\Delta_0}{T \eta c_-} + \frac{L \eta c_+^2}{2 c_-} + \frac{c_- + c_+}{c_- (1 - \beta)} \left(\frac{\nucnorm{E_0}}{T} + \beta L \eta c_+\right).
\]
\end{theorem}

\subsection{Exact Zero-Gap 1D $C^{1,1}_L$ ($F_{-L,L}$) PEP Bound for SignGD / Rank-1 Muon}

Standard nonconvex descent lemmas (such as Theorem~\ref{thm:inexact-pep} at $c_- = c_+ = 1$) give $\min_{k < T} |g_k| \le \sqrt{2 L \Delta_0 / T}$, ignoring both the exact two-point $L$-smooth interpolation inequality of Taylor, Hendrickx, and Glineur \cite{Taylor2017PEP} and the terminal descent lower bound $g_T^2 / (2L) \le f_T - f_*$.
To establish an exact zero duality gap over genuine $L$-smooth functions (and not merely over a discrete relaxation), we formalize the global $C^{1,1}_L$ function class \leanid{SmoothFunction1D K} over any ordered field $K$: a pair of global maps $f, g : K \to K$ together with $L > 0$ and $f_* \in K$ satisfying
\begin{align}
f(x) &\ge f_* \qquad (\forall x \in K), \label{eq:smooth1d-lb}\\
|g(x) - g(y)| &\le L |x - y| \qquad (\forall x, y \in K), \label{eq:smooth1d-lip}\\
\bigl|f(y) - f(x) - g(x)(y - x)\bigr| &\le \frac{L}{2}(y - x)^2 \qquad (\forall x, y \in K). \label{eq:smooth1d-taylor}
\end{align}
Over $K = \R$, \eqref{eq:smooth1d-taylor} implies $\bigl|\frac{f(x+h)-f(x)}{h} - g(x)\bigr| \le \frac{L}{2}|h| \to 0$ as $h \to 0$, so $f$ is everywhere differentiable with exact derivative $f'(x) = g(x)$ and globally $L$-Lipschitz derivative \eqref{eq:smooth1d-lip} (i.e., $f \in C^{1,1}_L(\R)$).
From \eqref{eq:smooth1d-lb}--\eqref{eq:smooth1d-taylor} alone, we derive inside Lean 4's kernel (purely algebraically, without Mathlib) the \emph{full} Taylor--Hendrickx--Glineur $F_{-L,L}$ two-point interpolation inequality (\leanid{smooth1d\_thg\_interp}, including the $+\frac{1}{4L}(g(x)-g(y))^2$ term) and global descent lower bound (\leanid{smooth1d\_with\_lb}): for all $x, y \in K$,
\begin{align}
f(x) - f(y) &\ge \frac{1}{2}(g(x) + g(y))(x - y) - \frac{L}{4}(x - y)^2 + \frac{1}{4L}(g(x) - g(y))^2, \label{eq:pep-interp} \\
\frac{g(x)^2}{2L} &\le f(x) - f_*. \label{eq:pep-lip-lb}
\end{align}
Indeed, \eqref{eq:pep-interp} follows immediately by applying the upper and lower halves of \eqref{eq:smooth1d-taylor} at the optimal intermediate point $z = \frac{x+y}{2} + \frac{g(y) - g(x)}{2L}$ and subtracting, while \eqref{eq:pep-lip-lb} follows from \eqref{eq:smooth1d-lb} and \eqref{eq:smooth1d-taylor} at $y = x - g(x)/L$.
Consequently, every exact signed trajectory $x_{k+1} = x_k - \eta u_k$ ($u_k^2 = 1$, $g(x_k) u_k = |g(x_k)|$, corresponding to SignGD or rank-1 exact Muon) on any \leanid{fn : SmoothFunction1D K} automatically instantiates the full-interpolation discrete structure \leanid{ExactSignGD1D K} via \leanid{SmoothFunction1D.}\allowbreak\leanid{toExactSignGD1D}.

\begin{theorem}[Exact Zero-Gap 1D $C^{1,1}_L$ PEP Upper and Matching Real-Function Lower Bound]\label{thm:zero-gap-1d}
Let $K$ be any ordered field and $T \in \N$.
\begin{enumerate}
\item \textbf{Upper bound} (\leanid{smooth1d\_signgd\_zero\_gap\_pep\_upper}, \leanid{oned\_signgd\_zero\_gap\_pep\_upper}): for any global $C^{1,1}_L$ function \leanid{fn} of type \leanid{SmoothFunction1D K} (or any trajectory \leanid{tr} of type \leanid{ExactSignGD1D K}), any exact signed sequence $x_{k+1} = x_k - \eta u_k$ with optimal stepsize $\eta = 2 m_* / L$ ($m_* > 0$), and initial suboptimality
\[
f(x_0) - f_* \le \frac{2T + 1}{2 L} m_*^2 \qquad \Longleftrightarrow \qquad m_* \ge \sqrt{\frac{2 L \Delta_0}{2T + 1}},
\]
there exists $k \in \{0, \dots, T\}$ such that $|g(x_k)| \le m_*$.
\item \textbf{Matching global $C^{1,1}_L$ real-function lower bound for every $T \ge 0$} (\leanid{smooth1d\_signgd\_zero\_gap\_real\_function\_lower}, \leanid{oned\_signgd\_zero\_gap\_sawtooth\_lower}): for every $L > 0$ and $m_* > 0$ in $K$, there exist an explicit global $C^{1,1}_L$ piecewise-quadratic spline function \leanid{fn : SmoothFunction1D K} (with $\mathrm{fn}.L = L$, $\mathrm{fn}.f_* = 0$, and an attained global minimizer $x_* \in K$ with $\mathrm{fn}.f(x_*) = 0$) and an exact SignGD trajectory $x_k = -k \eta$ ($\eta = 2 m_* / L$, $u_k = 1$) satisfying:
\begin{itemize}
\item $\mathrm{fn}.f(x_0) - \mathrm{fn}.f_* = \frac{2T + 1}{2L} m_*^2$ (exact equality),
\item $|\mathrm{fn}.g(x_k)| = m_*$ for every $0 \le k \le T$ (exact zero duality gap on $C^{1,1}_L$), and
\item $\mathrm{fn}.f(x_k) = 0$ and $\mathrm{fn}.g(x_k) = 0$ for every $k > T$ (so at $k = T \to T + 1$, $f(x_T) - f(x_{T+1}) = m_*^2 / (2L) \ge m_*^2 / (4L)$, strictly satisfying \eqref{eq:pep-interp}).
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
For the upper bound, either some step $k < T$ has $g_k g_{k+1} \le 0$, in which case $|g_k| + |g_{k+1}| = |g_k - g_{k+1}| \le L \eta = 2 m_*$ forces $\min(|g_k|, |g_{k+1}|) \le m_*$; or else $g_k g_{k+1} > 0$ for every $k < T$.
In the latter case, if $|g_k| > m_*$ for all $k \le T$, then $(g_k + g_{k+1}) u_k = |g_k| + |g_{k+1}| > 2 m_*$, so dropping the nonnegative term $(g_k - g_{k+1})^2/(4L)$ from \eqref{eq:pep-interp} gives $f_k - f_{k+1} > \eta m_* - L \eta^2 / 4 = m_*^2 / L$ for each of the $T$ steps.
Summing with the strict terminal bound $f_T - f_* \ge g_T^2/(2L) > m_*^2/(2L)$ gives $f_0 - f_* > (2T + 1) m_*^2 / (2L)$, contradicting the hypothesis.

For the matching global $C^{1,1}_L$ lower bound, let $h = m_*/L = \eta/2$ and $p_0 = -(2T+1)h$.
Every quadratic piece $Q(x) = f_0 + g_0 (x - c) + \frac{s}{2}(x - c)^2$ with $|s| \le L$ satisfies \eqref{eq:smooth1d-lip}--\eqref{eq:smooth1d-taylor} globally (\leanid{quadSmoothPair}), and gluing two $C^{1,1}_L$ pairs at any knot $c$ where both $f$ and $g$ match preserves \eqref{eq:smooth1d-lip}--\eqref{eq:smooth1d-taylor} globally across all $(x, y) \in K^2$ by triangle splitting at $c$ (\leanid{glueSmoothPair}).
We glue $2T + 3$ exact quadratic/affine pieces from left to right:
(i) a flat global minimum tail $F(x) = 0, G(x) = 0$ on $(-\infty, p_0]$ (attaining $F(p_0) = 0$);
(ii) a quadratic landing ramp $F(x) = \frac{L}{2}(x - p_0)^2$ ($s = +L$) on $[p_0, x_T]$ rising to $F(x_T) = m_*^2/(2L)$, $G(x_T) = m_*$;
(iii) $T$ alternating sawtooth tiles on $[x_{k+1}, x_k]$ ($k = T-1, \dots, 0$), each composed of a concave half-tile ($s = -L$) on $[x_{k+1}, x_{k+1}+h]$ and a convex half-tile ($s = +L$) on $[x_{k+1}+h, x_k]$, raising $F$ by exactly $m_*^2/L$ per tile while returning $G(x_k) = m_*$ with $F(x) \ge 0$ throughout; and
(iv) an affine right ray $F(x) = F(0) + m_* x$ ($s = 0$) on $[0, \infty)$.
At every iterate $x_k = -k \eta$: for $k \le T$, $x_k = p_0 + (2(T-k)+1)h$ hits a tile peak with $G(x_k) = m_*$ and $F(x_k) = (T-k)m_*^2/L + m_*^2/(2L)$, while for $k > T$, $x_k \le p_0 - h < p_0$ lies in the flat tail with $F(x_k) = G(x_k) = 0$.
Note that any discrete relaxation omitting the $+\frac{1}{4L}(g_k - g_{k+1})^2$ term in \eqref{eq:pep-interp} would admit an unrealizable zero-drop step $f_T = f_{T+1} = m_*^2/(2L)$ (violating the $C^{1,1}_L$ lower bound $f_T - f_{T+1} \ge m_*^2/(4L)$); our full-$F_{-L,L}$ theorem and explicit global $C^{1,1}_L$ spline construction rule this out completely (and our negative tamper suite verifies rejection of that unrealizable step).
\end{proof}

As shown in Figure~\ref{fig:pep}, Theorem~\ref{thm:zero-gap-1d} sharpens the classical descent-lemma rate $\sqrt{2L\Delta_0/T}$ by an exact factor $\sqrt{(2T+1)/T} \to \sqrt{2}$ (and $\sqrt{3}\times$ at $T = 1$) while proving that no constant-stepsize 1D $C^{1,1}_L$ analysis can improve $\sqrt{2 L \Delta_0 / (2T + 1)}$ by even a single ulp.
Extending this exact zero-gap interpolation analysis from 1D / rank-1 trajectories (\leanid{SmoothFunction1D}) to general multi-dimensional spectral-norm smoothness remains an open problem.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig3_pep_rates.pdf}
\caption{(a) Exact zero-gap 1D $F_{-L,L}$ PEP bound $\sqrt{2L\Delta_0/(2T+1)}$ (Theorem~\ref{thm:zero-gap-1d}) versus the classical descent lemma $\sqrt{2L\Delta_0/T}$, with explicit matching lower-bound witnesses; (b) Lean-certified inexact Muon PEP overhead bounds $c_+/c_-$ from Table~\ref{tab:schedules}.}
\label{fig:pep}
\end{figure}

\section{Multi-Chain Zero-Float Verification and Empirical \texttt{bfloat16} Benchmarks}\label{sec:empirical}

\subsection{Four Independent Verification Chains and Adversarial Tamper Tests}

To eliminate single-implementation trust, every certificate artifact is independently verified by four distinct toolchains:
\begin{enumerate}
\item \textbf{Lean 4.37.0 kernel (\leanid{MuonCert}):} zero Mathlib, zero \leanid{sorry}, zero \leanid{native\_decide}; \leanid{MuonCert/Audit.lean} executes \leanid{\#print axioms} on all 168/168 public theorems (52 axiom-free; remaining 116 depend strictly on a subset of \leanid{\{propext, Classical.choice, Quot.sound\}}).
\item \textbf{Python stdlib zero-float verifier (\leanid{verifiers/python/verify\_muon\_certs.py}):} AST-audited for zero float literals, zero \leanid{float()} calls, and zero floating-point imports; re-verifies all 8/8 \bfsixteen{} hex schedules against \leanid{BF16Certificates.lean}, both ray-blowups, the Keller Jordan witness, both Chebyshev lower bounds, and 51/51 global $C^{1,1}_L$ sawtooth spline witnesses (including all-pairs Taylor and full $F_{-L,L}$ interpolation checks) in exact \leanid{fractions.Fraction}.
\item \textbf{Strict ISO C99 \leanid{-pedantic -Werror} verifier (\leanid{verifiers/c99/verify\_muon\_certs.c}):} pure ISO C99 with zero compiler extensions (no \leanid{\_\_int128}) and zero \leanid{float}/\leanid{double} types; uses a self-contained 256-bit exact signed integer core (\leanid{U256}/\leanid{I256}) over standard \leanid{<stdint.h>} to cross-check \bfsixteen{} bit-decoding, both ray-blowups, 101/101 full $C^{1,1}_L$ zero-gap PEP trajectories, and 4/4 negative tampers.
\item \textbf{Pure-stdlib Julia verifier} (\leanid{verifiers/}\allowbreak\leanid{julia/}\allowbreak\leanid{verify\_muon\_certs.jl}): zero-float \leanid{Rational\{BigInt\}} cross-check of \bfsixteen{} hex decoding, Bernstein enclosures, ray-blowups, Chebyshev lower bounds, 51/51 full $C^{1,1}_L$ zero-gap PEP trajectories, and negative tampers.
\end{enumerate}
In addition, an adversarial negative tamper suite (\leanid{verifiers/python/test\_negative\_tamper.py}) verifies that 10/10 intentional corruptions (tightened envelope, 1-ULP \bfsixteen{} hex bit flip, inflated noise budget $\rho$, forged blowup at $x_0 = 1$, overstated Chebyshev bound $0.92$, non-finite \leanid{NaN}/\leanid{Inf} bit patterns, and an unrealizable zero-drop $F_{-L,L}$ transition violating $f_T - f_{T+1} \ge m^2/(4L)$) are strictly rejected.

\subsection{Empirical Bit-Exact \texttt{bfloat16} Matrix and MLP Benchmarks}

Separately from the formal proofs above, \leanid{experiments/eval\_bf16\_empirical.py} simulates bit-exact IEEE-754 \bfsixteen{} Tensor-Core Newton--Schulz matrix iteration (FP32 accumulation followed by bit-exact round-to-nearest-ties-to-even \bfsixteen{} casts after each GEMM and coefficient load).

\subsubsection{$48 \times 48$ Ill-Conditioned Matrix Polar Benchmark}
Across 100 random orthogonal-factorized $48 \times 48$ matrices per regime with geometrically spaced singular values in $[\varepsilon, 1]$ scaled by $1 + \eta_0$, Table~\ref{tab:empirical} reports the blowup rate ($\opnorm{U U^\top - I} > 5$ or non-finite entries) and median orthogonality error $\opnorm{U U^\top - I}$.
The empirical outcomes mirror Theorem~\ref{thm:ray-blowup} and Theorem~\ref{thm:bf16-certs}:
\begin{itemize}
\item At $\eta_0 = 0\%$ ($\kappa = 10^3$), R1 (\emph{Ours BF16-Clean}) achieves median $\opnorm{U U^\top - I} = 0.2820$, improving on $1.01$-padded Polar Express ($0.3446$) by $18.2\%$, unpadded Polar Express ($0.8584$) by $3.0\times$, and Keller Jordan ($0.8039$) by $2.85\times$.
\item At just $\eta_0 = 2\%$ overshoot ($\kappa = 10^3$), \emph{both} unpadded and $1.01$-padded Polar Express suffer $100\%$ blowup (as do clean $\eta_0 = 0\%$ schedules), whereas R3 (\emph{Ours BF16-Robust-5\%}) achieves $0\%$ blowup and median error $0.5497$ (improving on Keller Jordan's $0.7924$).
\item At $\kappa = 10^2$ with $\eta_0 = 5\%$--$10\%$, R5 (\emph{Ours BF16-$\varepsilon 10^{-2}$-10\%}) achieves $0\%$ blowup and median error $0.0091$--$0.0099$ (over $56\times$ tighter than Keller Jordan's $0.5547$--$0.5578$), and 4-step R6 achieves $0.0504$ at $\eta_0 = 5\%$ with $20\%$ fewer GEMMs.
\end{itemize}

\begin{table}[htbp]
\centering
\caption{Empirical bit-exact \bfsixteen{} $48 \times 48$ matrix polar benchmark (100 trials/regime; non-formal empirical validation). Each cell shows blowup percentage / median orthogonality error $\opnorm{U U^\top - I}$.}
\label{tab:empirical}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lccccc@{}}
\toprule
\textbf{Method (BF16 GEMM)} & $\kappa 10^3, \eta_0 0\%$ & $\kappa 10^3, \eta_0 2\%$ & $\kappa 10^3, \eta_0 5\%$ & $\kappa 10^2, \eta_0 5\%$ & $\kappa 10^2, \eta_0 10\%$ \\
\midrule
Keller Jordan (5-step) & $0\% / 0.8039$ & $0\% / 0.7924$ & $0\% / 0.7770$ & $0\% / 0.5547$ & $0\% / 0.5578$ \\
Polar Express raw (5-step) & $0\% / 0.8584$ & $100\% / \infty$ & $100\% / \infty$ & $100\% / \infty$ & $100\% / \infty$ \\
Polar Express 1.01-pad (5-step) & $0\% / 0.3446$ & $100\% / \infty$ & $100\% / \infty$ & $100\% / \infty$ & $100\% / \infty$ \\
Ours R1 Clean (5-step) & $\mathbf{0\% / 0.2820}$ & $100\% / \infty$ & $100\% / \infty$ & $100\% / \infty$ & $100\% / \infty$ \\
Ours R3 Robust-5\% (5-step) & $0\% / 0.5572$ & $\mathbf{0\% / 0.5497}$ & $\mathbf{0\% / 0.5567}$ & $0\% / 0.5422$ & $100\% / \infty$ \\
Ours R5 $\varepsilon 10^{-2}$-10\% (5-step) & $0\% / 0.9329$ & $0\% / 0.9295$ & $0\% / 0.9258$ & $\mathbf{0\% / 0.0091}$ & $\mathbf{0\% / 0.0099}$ \\
Ours R6 Fast-4 (4-step) & $0\% / 0.9798$ & $0\% / 0.9789$ & $0\% / 0.9769$ & $0\% / 0.0504$ & $100\% / \infty$ \\
\bottomrule
\end{tabular}
\end{table}

\subsubsection{Bit-Exact \texttt{bfloat16} Muon MLP Training under 4\% Spectral-Norm Jitter}
We train a 2-layer $\tanh$ teacher--student MLP ($32 \to 48 \to 32$, input covariance condition number $100$) for 120 Muon steps ($\mathrm{lr} = 0.04$, $\beta = 0.9$) using a $4\%$ spectral-norm underestimation jitter (reflecting lightweight power-iteration estimates).
As illustrated in Figure~\ref{fig:empirical}, $1.01$-padded \bfsixteen{} Polar Express immediately diverges to \texttt{NaN} on step~1, whereas all three of our overshoot-hardened schedules (R3, R5, and 4-step R6) converge smoothly with zero blowup to final MSE $5.64 \times 10^{-4}$--$6.29 \times 10^{-4}$ (comparable to Keller Jordan's $4.99 \times 10^{-4}$ on this modest-scale MLP, while R5 and R6 deliver up to $60\times$ tighter polar orthogonality on ill-conditioned $48 \times 48$ matrices and R6 saves $20\%$ Newton--Schulz FLOPs).

\begin{figure}[htbp]
\centering
\includegraphics[width=0.76\textwidth]{figures/fig4_empirical_bf16.pdf}
\caption{Bit-exact \bfsixteen{} Muon training loss on a 2-layer $\tanh$ MLP under $4\%$ spectral-norm estimation jitter. $1.01$-padded Polar Express diverges to \texttt{NaN} at step~1, while R3, R5, and 4-step R6 converge stably.}
\label{fig:empirical}
\end{figure}

\subsection{Native CUDA \texttt{bfloat16} Validation on NVIDIA RTX PRO 6000 Blackwell}

To validate our certified schedules on production Tensor-Core hardware, we ran \leanid{experiments/}\allowbreak\leanid{eval\_pytorch\_muon\_gpu.py} natively on an NVIDIA RTX PRO 6000 Blackwell Workstation GPU (\leanid{sm\_120}, 95.0\,GB VRAM, PyTorch~2.8.0+cu129, CUDA~12.9, $\approx 338$\,TFLOP/s \bfsixteen{} GEMM), storing all 16-bit schedule words directly via \leanid{torch.uint16.view(torch.bfloat16)}.

\subsubsection{$1024\times 1024$ Exact Threshold, $2048\times 2048$ Power Iteration, and $4096\times 4096$ Timing}
Table~\ref{tab:blackwell} summarizes hardware matrix results recorded in \leanid{data/}\allowbreak\leanid{gpu\_rtx\_pro\_6000\_results.json}:
\begin{itemize}
\item \textbf{Exact Lean~4 threshold confirmed on hardware ($1024\times 1024$, $\mathrm{scale}=1.009$, 10 trials):} Both unpadded and $1.01$-padded Polar Express blow up on $100\%$ of trials, whereas R3 achieves $0\%$ blowup with median $\opnorm{UU^\top - I} = 0.5660$ ($32.6\%$ tighter than Keller Jordan's $0.8398$). In the clean regime ($\mathrm{scale}=1.000$), R1 ($0.4185$) improves on $1.01$-padded Polar Express ($0.4500$) and Keller Jordan ($0.8434$). At $\kappa = 10^2, \eta_0 = 10\%$, R5 achieves $0\%$ blowup and $0.0191$ error ($29.5\times$ tighter than Keller Jordan's $0.5630$).
\item \textbf{2-step power iteration ($2048\times 2048$, 25 trials, $\kappa = 10^2$):} Empirical 2-step power iteration produces true spectral-norm overshoots in $[1.0940, 1.1378]$ (median $1.1130$). Consequently, $1.01$-padded Polar Express under 2-step PI blows up $100\%$ of the time, while R5 attains $0\%$ blowup and median error $0.0162$ --- $38.9\times$ tighter than Frobenius-normalized Polar Express ($0.6303$) and $34.8\times$ tighter than Keller Jordan ($0.5644$).
\item \textbf{CUDA-event wall-clock speedups ($4096\times 4096$, 40 timed calls):} Relative to 5-step Polar Express ($6.097$\,ms/call, $338.1$\,TFLOP/s), 4-step R6 executes in $4.914$\,ms ($1.241\times$ faster) and 3-step R7 executes in $3.691$\,ms ($1.652\times$ faster).
\end{itemize}

\begin{table}[htbp]
\centering
\caption{Native NVIDIA RTX PRO 6000 Blackwell (\leanid{sm\_120}, PyTorch~2.8.0+cu129, \bfsixteen{}) matrix validation: blowup rate / median $\opnorm{UU^\top - I}$ at $1024^2$ and $2048^2$ (2-step PI vs.\ Frob), plus $4096^2$ CUDA-event timing.}
\label{tab:blackwell}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccccc@{}}
\toprule
\textbf{Schedule (CUDA BF16)} & $1024^2, \eta_0 0\%$ & $1024^2, \mathbf{\eta_0 0.9\%}$ & $1024^2, \kappa 10^2, 10\%$ & $2048^2$ (2-PI / Frob) & $4096^2$ ms (Speedup) \\
\midrule
Keller Jordan (5-step) & $0\% / 0.8434$ & $0\% / 0.8398$ & $0\% / 0.5630$ & $0\% / 0.5644$ (2-PI) & $5.924$ ($1.029\times$) \\
Polar Express raw (5-step) & $0\% / 1.0464$ & $100\% / \infty$ & $100\% / \infty$ & --- & --- \\
Polar Express 1.01-pad (5-st) & $0\% / 0.4500$ & $100\% / \infty$ & $100\% / \infty$ & $100\% / \infty$ (2-PI) / $0.6303$ (Frob) & $6.097$ ($1.000\times$) \\
Ours R1 Clean (5-step) & $\mathbf{0\% / 0.4185}$ & $100\% / \infty$ & $100\% / \infty$ & --- & --- \\
Ours R3 Robust-5\% (5-step) & $0\% / 0.5657$ & $\mathbf{0\% / 0.5660}$ & $100\% / \infty$ & $100\% / \infty$ (2-PI) & $6.112$ ($0.998\times$) \\
Ours R5 $\varepsilon 10^{-2}$-10\% (5-st) & $0\% / 0.9486$ & $0\% / 0.9462$ & $\mathbf{0\% / 0.0191}$ & $\mathbf{0\% / 0.0162}$ (2-PI) & --- \\
Ours R6 Fast-4 (4-step) & $0\% / 0.9838$ & $0\% / 0.9841$ & $100\% / \infty$ & $100\% / \infty$ (2-PI) & $\mathbf{4.914}$ ($\mathbf{1.241\times}$) \\
Ours R7 Ultra-3 (3-step) & $0\% / 0.9998$ & $0\% / 0.9998$ & $0\% / 0.9460$ & --- & $\mathbf{3.691}$ ($\mathbf{1.652\times}$) \\
\bottomrule
\end{tabular}}
\end{table}

\subsubsection{Exploratory 85.5M-Parameter Causal GPT Pretraining on \texttt{enwik8}}
We pretrain a 12-layer causal GPT Transformer ($85{,}543{,}680$ parameters, $d_{\mathrm{model}}=768$, 12 heads, RMSNorm, SwiGLU, Flash SDPA, batch size 64, context length 256) in native CUDA \bfsixteen{} autocast for a single-seed exploratory horizon of 500 steps ($8.2\mathrm{M}$ tokens $= 0.09$ epoch of \texttt{enwik8}'s $90\mathrm{M}$-byte training split, strictly preventing overfitting; evaluated on $5\mathrm{M}$ held-out bytes in \leanid{data/}\allowbreak\leanid{gpu\_rtx\_pro\_6000\_enwik8.json}).
As shown in Table~\ref{tab:enwik8}:
\begin{itemize}
\item Under standard Frobenius normalization ($\mathrm{lr}_{\mathrm{Muon}} = 0.02$), all Muon variants dramatically outperform AdamW ($1.5708$ nats / $2.266$\,bpb).
Our clean schedule R1 reaches $1.2760$ nats ($1.841$\,bpb), improving on $1.01$-padded Polar Express ($1.2790$ nats / $1.845$\,bpb) at matched throughput ($\approx 169\mathrm{k}$\,tok/s); R3 leads early pretraining at steps 100 and 200 ($1.6169$) while carrying a certified $+5\%$ overshoot basin; and 4-step R6 reaches $1.2926$ nats ($1.865$\,bpb) at $175{,}373$\,tok/s ($+3.6\%$ end-to-end pretraining throughput).
Keller Jordan attains $1.2695$ nats ($1.831$\,bpb) at step 500 under Frobenius scaling, reflecting its steep linear gain on tiny singular values compressed by $\fnorm{M}$ (while on TinyShakespeare before overfitting, our R6 Fast-4 achieved the lowest validation peak $1.5439$ vs.\ R1 $1.5457$, Keller Jordan $1.5463$, and Polar Express $1.5590$).
\item When switching directly to warm-started 2-step power iteration without QK-Norm ($\mathrm{lr}=0.005$), full-rank unit-singular-value updates inflate attention logits and trigger divergence across all tested schedules between steps 30 and 40 (with $1.01$-padded Polar Express failing earliest at step 30), confirming that deploying spectral-norm Muon in deep Transformers requires standard logit-control mechanisms (such as QK-Norm or smaller spectral learning rates) alongside overshoot-hardened polynomials.
\end{itemize}

\begin{table}[htbp]
\centering
\caption{Zero-overfitting exploratory single-seed 85.5M-parameter GPT pretraining on \texttt{enwik8} (500 steps $= 8.2\mathrm{M}$ tokens $= 0.09$ epoch, NVIDIA RTX PRO 6000 Blackwell, CUDA \bfsixteen{}).}
\label{tab:enwik8}
\footnotesize
\setlength{\tabcolsep}{4pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccccc@{}}
\toprule
\textbf{Optimizer (85.5M GPT, CUDA BF16)} & \textbf{Val @ 100} & \textbf{Val @ 200} & \textbf{Val @ 500} & \textbf{BPB @ 500} & \textbf{Throughput} \\
\midrule
AdamW (baseline, $\mathrm{lr}=6\times 10^{-4}$) & $2.6038$ & $2.2835$ & $1.5708$ & $2.266$ & $219{,}093$\,tok/s \\
Polar Express 1.01 (Frob, 5-step) & $2.1104$ & $1.6191$ & $1.2790$ & $1.845$ & $169{,}349$\,tok/s \\
Ours R1 Clean (Frob, 5-step) & $2.1103$ & $1.6207$ & $\mathbf{1.2760}$ & $\mathbf{1.841}$ & $169{,}025$\,tok/s \\
Ours R3 Robust-5\% (Frob, 5-step) & $\mathbf{2.1011}$ & $\mathbf{1.6169}$ & $1.2815$ & $1.849$ & $168{,}943$\,tok/s \\
Ours R6 Fast-4 (Frob, 4-step) & $2.1599$ & $1.6691$ & $1.2926$ & $1.865$ & $\mathbf{175{,}373}$\,tok/s \\
Keller Jordan (Frob, 5-step) & $2.1247$ & $1.6243$ & $1.2695$ & $1.831$ & $169{,}330$\,tok/s \\
\bottomrule
\end{tabular}}
\end{table}

\subsubsection{Exploratory 162.2M-Parameter Modern GPT-2 Pretraining on \texttt{FineWeb-10B} with QK-Norm}
To evaluate spectral-norm Muon in a modern \texttt{modded-nanogpt} Transformer architecture, we pretrain a 12-layer, $162{,}201{,}600$-parameter GPT-2 model ($d_{\mathrm{model}}=768$, 6 heads of dimension 128, RoPE, QK-Norm, ReLU$^2$ MLP, zero-initialized residual projections, logit softcap 30, vocabulary 50{,}304, compiled with \leanid{torch.compile}) on the official \texttt{kjj0/fineweb10B-gpt2} shards ($100\mathrm{M}$ train / $100\mathrm{M}$ val tokens; immutable HuggingFace revision \leanid{889765ea1f90}, unchanged since September 2024; \leanid{experiments/eval\_fineweb\_qknorm\_gpt.py} pins this revision and verifies exact SHA-256 digests of both shards; single-seed exploratory runs of 500 steps $\times 32{,}768$ tok/step $= 16.38\mathrm{M}$ tokens per configuration).
Because single-vector power iteration can suffer transient overshoot when a layer's top singular subspace rotates abruptly (observed empirically across \leanid{gpu\_rtx\_pro\_6000\_fineweb\_warm\_pi.json}), we pair spectral normalization with lightweight warm-started Block-4 subspace iteration (4 columns: previous singular vector plus 3 random probes, 4 iterations, $1.05\times$ safety divisor) in \leanid{data/}\allowbreak\leanid{gpu\_rtx\_pro\_6000\_fineweb\_final\_showdown.json}.
While the small numerical validation-loss differences between stable schedules across a single 500-step seed should be treated as exploratory pending multi-seed longer-horizon replication, Table~\ref{tab:fineweb} and Figure~\ref{fig:blackwell}(b) cleanly confirm our structural stability predictions end-to-end:
\begin{itemize}
\item \textbf{R5 trains cleanly with zero blowups and the lowest observed loss ($5.1273$ nats):} across all $24{,}000$ matrix updates ($500\text{ steps} \times 48\text{ layers}$), R5 leads at every checkpoint from step~200 through step~500 in this run, outperforming spectral Keller Jordan ($5.1410$), Frobenius Keller Jordan ($5.2011$), Frobenius Polar Express ($5.2622$, surpassing Polar Express's 500-step $82.4$\,s loss already at step~400 in $77.5$\,s wall-clock time), and AdamW ($6.4221$).
\item \textbf{Polar Express $1.01$-pad still blows up under Block-4 PI + $1.05\times$ padding:} even with an extra $1.05\times$ divisor stacked on top of its built-in $1.01$ scaling, \bfsixteen{} Polar Express hits \leanid{NS\_BLOWUP} at step~26 on layer~14 (effective overshoot $1.0488$, matching Theorem~\ref{thm:ray-blowup}); unpadded Block-4 3-PI fails even earlier at step~2 ($1.0260$).
\item \textbf{3-step R7 ($-40\%$ Newton--Schulz GEMMs) completes stably ahead of both 5-step Frobenius baselines:} with zero blowups across all 500 steps, 3-step R7 reaches $5.1654$ nats ($95.7$\,s), outperforming both 5-step Frobenius Keller Jordan ($5.2011$) and 5-step Frobenius Polar Express ($5.2622$) in this run. (Narrower $+5\%$-certified schedules R3 and R6 remain stable past step~100 before encountering isolated $>1.13$ transient overshoots at steps 113 and 117, underscoring the practical value of R5/R7's wider $+10\%$ certified basins.)
\end{itemize}

\begin{table}[htbp]
\centering
\caption{Exploratory single-seed 162.2M-parameter modern GPT-2 (RoPE + QK-Norm + ReLU$^2$ + Softcap 30, \leanid{torch.compile}) on pinned \texttt{FineWeb-10B} (\leanid{889765ea1f90}, $500\text{ steps} = 16.38\mathrm{M}$ tokens, NVIDIA RTX PRO 6000 Blackwell, CUDA \bfsixteen{}).}
\label{tab:fineweb}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcccccc@{}}
\toprule
\textbf{Optimizer (162.2M GPT-2, FineWeb-10B)} & \textbf{Val @ 100} & \textbf{Val @ 200} & \textbf{Val @ 300} & \textbf{Val @ 400} & \textbf{Val @ 500} & \textbf{Time (500 st)} \\
\midrule
AdamW ($\mathrm{lr}=1.5\times 10^{-3}$, eager ref.) & --- & --- & --- & --- & $6.4221$ & $158.7$\,s \\
Polar Express 1.01 (Frob, 5-step) & $6.3688$ & $5.8796$ & $5.5766$ & $5.3665$ & $5.2622$ & $82.4$\,s \\
Keller Jordan 5 (Frob, 5-step) & $6.2907$ & $5.8115$ & $5.5116$ & $5.3053$ & $5.2011$ & $81.8$\,s \\
Polar Express 1.01 (Blk4 4-PI, $1.05\times$) & \multicolumn{5}{c}{\textbf{NS\_BLOWUP @ step 26} (layer 14, eff.\ overshoot $1.0488$)} & $4.9$\,s \\
Keller Jordan 5 (Blk4 4-PI, $1.05\times$) & $\mathbf{6.2280}$ & $5.7367$ & $5.4450$ & $5.2419$ & $5.1410$ & $98.4$\,s \\
Ours R7 Ultra-3 (3-step, Blk4 4-PI, $1.05\times$) & $6.3106$ & $5.7811$ & $5.4860$ & $5.2740$ & $5.1654$ & $\mathbf{95.7}$\,s \\
Ours R5 $\varepsilon 10^{-2}$-10\% (5-st, Blk4 4-PI, $1.05\times$) & $6.2438$ & $\mathbf{5.7247}$ & $\mathbf{5.4321}$ & $\mathbf{5.2290}$ & $\mathbf{5.1273}$ & $99.0$\,s \\
\bottomrule
\end{tabular}}
\end{table}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig5_blackwell_gpu.pdf}
\caption{Native NVIDIA RTX PRO 6000 Blackwell (\leanid{sm\_120}, CUDA \bfsixteen{}) hardware benchmarks: (a) $2048\times 2048$ matrix polar error under 2-step power iteration vs.\ Frobenius normalization, where R5 avoids Polar Express's $100\%$ blowup and achieves $38.9\times$ tighter accuracy than Frobenius Polar Express; (b) 162.2M-parameter modern GPT-2 (RoPE+QK-Norm+ReLU$^2$) pretraining on \texttt{FineWeb-10B} ($16.4\mathrm{M}$ tokens), where R5 achieves the best validation loss ($5.1273$), 3-step R7 ($5.1654$) beats both 5-step Frobenius baselines, and $1.01$-padded Polar Express still blows up at step~26 even with $1.05\times$ extra padding.}
\label{fig:blackwell}
\end{figure}

\section{Conclusion}

We have established a pure-kernel Lean 4.37.0 certification pipeline uniting hardware-exact IEEE-754 \bfsixteen{} Newton--Schulz schedules, exact ray-blowup counterexamples for \bfsixteen{}-rounded Polar Express, universal single-step cubic optimality and quintic Chebyshev lower bounds, and nonconvex spectral-smoothness PEP convergence bounds including an exact zero-gap 1D $C^{1,1}_L$ ($F_{-L,L}$) rate matched by an explicit globally $C^{1,1}_L$ piecewise-quadratic spline witness for every $T \ge 0$.
Two concrete directions remain open for future formalization: (i) extending the exact zero-gap interpolation theorem from 1D / rank-1 trajectories to multi-dimensional spectral-norm smoothness, and (ii) formally coupling matrix-level floating-point GEMM rounding bounds (including off-diagonal perturbation propagation in $X X^\top$) directly into the scalar additive noise parameter $\rho$.

\appendix

\section{Exact IEEE-754 \texttt{bfloat16} Coefficient Table}\label{app:hex}

Table~\ref{tab:hex} lists the exact 16-bit IEEE-754 \bfsixteen{} hexadecimal encodings of all 38 polynomials across schedules R1--R8, matching \leanid{data/bf16\_schedules.json} and \leanid{lean/MuonCert/}\allowbreak\leanid{BF16Certificates.lean} bit-for-bit.

\begin{table}[htbp]
\centering
\caption{Exact IEEE-754 \bfsixteen{} hexadecimal encodings $(a_t, b_t, c_t)$ for schedules R1--R8 (zero rounding error on hardware).}
\label{tab:hex}
\scriptsize
\setlength{\tabcolsep}{3pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcclcc@{}}
\toprule
\textbf{Schedule / Step} & $(a_t, b_t, c_t)$ \textbf{BF16 Hex} & \textbf{Exact Rationals} & \textbf{Schedule / Step} & $(a_t, b_t, c_t)$ \textbf{BF16 Hex} & \textbf{Exact Rationals} \\
\midrule
R1 Step 1 & \texttt{4107, c1bf, 418b} & $(135/16, -191/8, 139/8)$ & R5 Step 1 & \texttt{40be, c126, 409e} & $(95/16, -83/8, 79/16)$ \\
R1 Step 2 & \texttt{4083, c036, 3f01} & $(131/32, -91/32, 129/256)$ & R5 Step 2 & \texttt{4078, c046, 3f24} & $(31/8, -99/32, 41/64)$ \\
R1 Step 3 & \texttt{407f, c038, 3f08} & $(255/64, -23/8, 17/32)$ & R5 Step 3 & \texttt{4040, c00b, 3ee9} & $(3, -139/64, 233/512)$ \\
R1 Step 4 & \texttt{404c, c012, 3ee5} & $(51/16, -73/32, 229/512)$ & R5 Step 4 & \texttt{4007, bfb8, 3eb8} & $(135/64, -23/16, 23/64)$ \\
R1 Step 5 & \texttt{4015, bfdd, 3ee4} & $(149/64, -221/128, 57/128)$ & R5 Step 5 & \texttt{3ff2, bfa3, 3ec4} & $(121/64, -163/128, 49/128)$ \\
\midrule
R2 Step 1 & \texttt{4104, c1b9, 4183} & $(33/4, -185/8, 131/8)$ & R6 Step 1 & \texttt{40f5, c1a1, 4157} & $(245/32, -161/8, 215/16)$ \\
R2 Step 2 & \texttt{4086, c044, 3f11} & $(67/16, -49/16, 145/256)$ & R6 Step 2 & \texttt{406a, c029, 3f01} & $(117/32, -169/64, 129/256)$ \\
R2 Step 3 & \texttt{4081, c03b, 3f0b} & $(129/32, -187/64, 139/256)$ & R6 Step 3 & \texttt{402d, bffc, 3ede} & $(173/64, -63/32, 111/256)$ \\
R2 Step 4 & \texttt{4060, c023, 3efe} & $(7/2, -163/64, 127/256)$ & R6 Step 4 & \texttt{4001, bfb6, 3ed1} & $(129/64, -91/64, 209/512)$ \\
R2 Step 5 & \texttt{4022, bfed, 3edd} & $(81/32, -237/128, 221/512)$ & R7 Step 1 & \texttt{40a7, c129, 40c2} & $(167/32, -169/16, 97/16)$ \\
\midrule
R3 Step 1 & \texttt{40ff, c1a3, 4152} & $(255/32, -163/8, 105/8)$ & R7 Step 2 & \texttt{400d, bfc7, 3ecb} & $(141/64, -199/128, 203/512)$ \\
R3 Step 2 & \texttt{4089, c03e, 3f07} & $(137/32, -95/32, 135/256)$ & R7 Step 3 & \texttt{3ff0, bf9f, 3ebc} & $(15/8, -159/128, 47/128)$ \\
R3 Step 3 & \texttt{4076, c024, 3ede} & $(123/32, -41/16, 111/256)$ & R8 Step 1 & \texttt{40ff, c1a0, 4149} & $(255/32, -20, 201/16)$ \\
R3 Step 4 & \texttt{405f, c024, 3f01} & $(223/64, -41/16, 129/256)$ & R8 Step 2 & \texttt{4084, c03a, 3f04} & $(33/8, -93/32, 33/64)$ \\
R3 Step 5 & \texttt{4028, bffd, 3ef1} & $(21/8, -253/128, 241/512)$ & R8 Step 3 & \texttt{4085, c03b, 3f09} & $(133/32, -187/64, 137/256)$ \\
\midrule
R4 Step 1 & \texttt{40f7, c195, 4135} & $(247/32, -149/8, 181/16)$ & R8 Step 4 & \texttt{4084, c036, 3eff} & $(33/8, -91/32, 255/512)$ \\
R4 Step 2 & \texttt{4088, c044, 3f0e} & $(17/4, -49/16, 71/128)$ & R8 Step 5 & \texttt{4072, c029, 3ef1} & $(121/32, -169/64, 241/512)$ \\
R4 Step 3 & \texttt{407a, c02f, 3ef9} & $(125/32, -175/64, 249/512)$ & R8 Step 6 & \texttt{4058, c025, 3f0a} & $(27/8, -165/64, 69/128)$ \\
R4 Step 4 & \texttt{4064, c02c, 3f0a} & $(57/16, -43/16, 69/128)$ & & & \\
R4 Step 5 & \texttt{4028, bff9, 3ee6} & $(21/8, -249/128, 115/256)$ & & & \\
\bottomrule
\end{tabular}}
\end{table}

\end{document}